\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={},pdftitle={An operator obstruction to coding eventual equality of reals in Banach spaces}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\ops}{\mathcal L}
\newcommand{\comp}{\mathcal K}
\newcommand{\iso}{\simeq_X}
\newcommand{\eps}{\varepsilon}
\newcommand{\cantor}{2^{\N}}
\newcommand{\ek}{E_{K_\sigma}}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\dist}{dist}
\title[An operator obstruction to coding eventual equality]{An operator obstruction to coding eventual equality of reals in Banach spaces}
\date{}
\begin{document}
\begin{abstract}
Let $X$ be a separable infinite-dimensional Banach space such that
$\mathcal L(Y,X)$ is norm separable for every closed subspace $Y$ of $X$.
We prove that eventual equality of bits is Borel reducible to isomorphism
of infinite-dimensional closed subspaces of $X$, whereas eventual equality
of reals does not reduce to it. The obstruction comes from composing summably small
changes of subspace along a sequence of single-coordinate replacements.
Applied to the reflexive space of Wang and Zhu, this rules out a universal
strengthening of the Ferenczi--Rosendal conjecture from $E_0$ to
$E_1$ or to the bounded-difference relation $E_{K_\sigma}$.
\end{abstract}
\maketitle

\section{The separation}

All spaces are over a fixed field $\F=\mathbb R$ or $\mathbb C$.
For a separable infinite-dimensional Banach space $X$, let $\Sub(X)$
be its infinite-dimensional closed linear subspaces with the Effros
Borel structure, generated by the sets of subspaces meeting a given open
set. Write $\iso$ for linear isomorphism on $\Sub(X)$.
For equivalence relations $E,F$ on standard Borel spaces, $E\leq_B F$
means that a Borel map $f$ satisfies $x\,E\,y$ if and only if
$f(x)\,F\,f(y)$.

Put $\N=\{1,2,\ldots\}$, $C=\cantor$ and $P=C^{\N}$. Eventual
equality on $C$ is denoted by $E_0$, and on $P$ by $E_1$. In the
second relation a single coordinate is a whole element of $C$.
On $\prod_{n\geq1}\{0,\ldots,n\}$ put
\[
 a\,\ek\, b\quad\Longleftrightarrow\quad \sup_n|a_n-b_n|<\infty .
\]
We have $E_1\leq_B\ek$. Indeed, fix a bijection $\pi:\N^2\to\N$
with $\pi(n,k)\geq n$ and send $x$ to the sequence with entry
$n x_n(k)$ at $\pi(n,k)$. The sup distance between the codes for $x$ and $y$
is the supremum of the indices of the rows on which $x$ and $y$ differ,
with empty supremum zero.

Ferenczi and Rosendal \cite{FR} call $X$ ergodic if $E_0\leq_B(\iso)$.
Their conjecture asserts this for every separable non-Hilbertian $X$,
where Hilbertian means isomorphic to a Hilbert space. See
\cite[Conjecture~1.9]{CDF} and the proposed proof by D'Ambrosio
of Nth Research Collective \cite[Theorem~1]{N}.
Ferenczi and Medina Galego \cite{FG} obtained the stronger lower bound
$\ek$ for $c_0$ and for $\ell_p$, $1\leq p<2$. Can the stronger bound,
or even $E_1$, hold for every non-Hilbertian $X$?

\begin{theorem}\label{main}
Suppose $X$ is separable and infinite dimensional, and
\begin{equation}\label{sep}
 \ops(Y,X)\text{ is separable in operator norm for every }Y\in\Sub(X).
\end{equation}
Then
\[
 E_0\leq_B(\iso),\qquad E_1\not\leq_B(\iso),\qquad
 \ek\not\leq_B(\iso).
\]
\end{theorem}

\begin{corollary}\label{wz}
There is a separable reflexive non-Hilbertian real Banach space
with a bimonotone Schauder basis satisfying all three conclusions
of Theorem~\ref{main}.
\end{corollary}
\begin{proof}
Take the real space $X$ of Wang and Zhu \cite[Theorem~1.2]{WZ}.
For each $Y\in\Sub(X)$ they obtain
\[
 \ops(Y,X)=\mathbb R\iota_Y\oplus\comp(Y,X),
\]
where $\iota_Y$ is the inclusion and $\comp$ denotes compact operators.
As $Y$ is separable and reflexive, $Y^*$ is separable. Finite sums of
rank-one operators formed from countable dense subsets of $Y^*$ and $X$
are dense among the finite-rank operators. Composing a compact operator
with the basis projections of $X$ approximates it in norm, since these
projections are uniformly bounded and converge to the identity uniformly
on compact sets. This proves \eqref{sep}. A Hilbertian $X$ would have
nonseparable $\ops(X,X)$, by conjugating the coordinate projections
associated with all subsets of $\N$ in $\ell_2$.
\end{proof}

The corollary uses the assertion of \cite{WZ} for maps defined on
\emph{arbitrary subspaces}. The scalar-plus-compact formula on $X$
alone would not justify this application. Neither \cite{N} nor the
construction discussed in the appendix is needed for the corollary.

\section{Small changes of subspace}

For $0<\eps<1$ write $Y\,R_\eps\,Z$ if there is an onto isomorphism
$T:Y\to Z$ with $\|T-\iota_Y\|_{Y\to X}<\eps$, viewing $T$ as
$X$-valued. We will use two facts about this directed relation.

\begin{lemma}\label{cover}
Both $R_\eps$ and $\iso$ are analytic. Under \eqref{sep}, each
isomorphism class has a countable cover by analytic sets $A$ with
$A\times A\subset R_\eps$.
\end{lemma}
\begin{proof}
For analyticity take sequences $(y_j)$ and $(z_j)$ dense in $Y$ and $Z$,
respectively. Being such a sequence is Borel, by testing membership
and hits on a countable base. Membership of $v$ in $Y$ is the condition
$\dist(v,Y)=0$, with the distance jointly Borel by continuity in $v$
and the Effros definition. For some rational $0<r<\eps$ require
\[
 \left\|\sum_j a_j(z_j-y_j)\right\|
       \leq r\left\|\sum_j a_jy_j\right\|
\]
for all finitely supported rational scalar lists, using Gaussian rationals
over $\mathbb C$. These countably many tests give a well-defined map
$y_j\mapsto z_j$ extending by continuity to a linear map bounded below
by $1-r$. Its range is dense and closed in $Z$. Conversely any witness
to $R_\eps$ supplies the lists. Projection gives analyticity. For
isomorphism use the two-sided comparison of the two sums with some
integer constant in place of this test.

Fix a representative $V$ of the class. For each integer $m\geq1$
consider the closed set of $A\in\ops(V,X)$ satisfying
$\|Av\|\geq m^{-1}\|v\|$ for every $v$. Cover this set by countably
many relatively open balls of radius $\eps/(3m)$ in operator norm.
The range map $A\mapsto A(V)$ is Borel there, as hits on open sets
can be tested on a fixed countable dense subset of $V$. Thus each ball
gives an analytic set of ranges. For $A,B$ in the same ball,
\[
 \|BA^{-1}-\iota_{A(V)}\|\leq m\|B-A\|<\eps ,
\]
where $A^{-1}$ acts on $A(V)$. Taking all $m$ gives the cover.
\end{proof}

\section{Why eventual equality of reals cannot be coded}

Let $\nu$ be fair coin product measure on $C$ and $\mu=\nu^{\N}$ on $P$.
Write $x[n:u]$ for $x$ with its $n$th coordinate replaced by $u\in C$.
We use the universal measurability and Baire property of analytic sets
and Lusin's theorem in their standard forms \cite{K}.

\begin{lemma}\label{replace}
Assume \eqref{sep}. Suppose $f:P\to\Sub(X)$ is Borel and
$x\,E_1\,y$ implies $f(x)\simeq_X f(y)$. Given a Borel set
$K\subset P$ of positive measure and numbers $0<\eps_n<1$,
there is a Borel $G\subset K$ of full measure in $K$ such that for
every $x\in G$ and every $n$, a positive $\nu$-measure set of $u$
satisfies
\[
 x[n:u]\in G,\qquad f(x)\,R_{\eps_n}\, f(x[n:u]).
\]
\end{lemma}
\begin{proof}
Fix $n$ and let $B_n\subset P\times C$ be the analytic set of
$(x,u)$ satisfying the displayed conditions with $K$ in place of $G$
and $x\in K$. First we show that $(B_n)_x$ has positive measure
for almost every $x\in K$.

Write $x=(w,v)$, separating the $n$th coordinate $v$ from all the
others $w$. For fixed $w$, all $f(w,v)$ are isomorphic. Pulling
back the cover in Lemma~\ref{cover} and intersecting with the section
$K_w$ gives countably many measurable sets covering $K_w$. Almost
every $v\in K_w$ belongs to a member of positive measure, since the
union of the null members is null. Each $u$ in that member belongs
to $(B_n)_{(w,v)}$.

For clarity, these covers need not vary measurably with $w$.
Choose Borel sets $D_n\subset B_n\subset H_n$ with
$(\mu\times\nu)(H_n\setminus D_n)=0$. By Fubini, for almost every $w$
and almost every $v$ the $u$-sections of $D_n$ and $H_n$ agree up
to a null set. The fixed-$w$ argument therefore gives
$\nu((D_n)_x)>0$ for almost every $x\in K$.

Set $G_0=\{x\in K:\nu((D_n)_x)>0\text{ for every }n\}$ and define
\[
 G_{j+1}=\bigl\{x\in G_j:
 \nu\{u:x[n:u]\in K\setminus G_j\}=0\text{ for every }n\bigr\}.
\]
These sets are Borel by integration of Borel indicators. Each has full
measure in $K$ by induction, since replacing one coordinate by an
independent sample preserves $\mu$. For $x\in G=\bigcap_jG_j$ the
replacements landing in $K\setminus G$ form a null set for each $n$.
Removing them from $(D_n)_x$ proves the claim.
\end{proof}

\begin{proof}[Proof of the two non-reductions in Theorem~\ref{main}]
Take any $f$ as in Lemma~\ref{replace}. Fix a countable dense sequence
$(v_i)$ in $X$. By Lusin's theorem applied to the Borel map
$x\mapsto(\dist(v_i,f(x)))_i$, choose a compact $K\subset P$ of
positive measure on which this map is continuous. Apply
Lemma~\ref{replace} with $\eps_n=2^{-n-2}$. Start with $x^0\in G$.
At step $n$ choose $x^n\in G$ differing from $x^{n-1}$ precisely in
coordinate $n$, with an onto isomorphism
\[
 T_n:Y_{n-1}\longrightarrow Y_n,\qquad
 \|T_n-\iota_{Y_{n-1}}\|<\eps_n,\qquad Y_j=f(x^j).
\]
The new coordinate can be chosen different because $\nu$ is atomless.
The sequence converges to $x^\infty\in K$ differing from $x^0$ in
every coordinate.

Let $S_0=\iota_{Y_0}$ and $S_n=T_n\cdots T_1$, regarded as maps
from $Y_0$ into $X$. For $b=\prod_n(1-\eps_n)>0$ and
$B=\prod_n(1+\eps_n)<\infty$,
\[
 b\|y\|\leq\|S_ny\|\leq B\|y\|,\qquad
 \|S_n-S_{n-1}\|\leq B\eps_n.
\]
Thus $S_n$ converges in norm to $S$ bounded below by $b$.
For fixed $v\in X$, the infimum defining $\dist(v,S_nY_0)$ can
be restricted to $\|y\|\leq (2\|v\|+1)/b$, since $0$ is available.
The same holds for $S$. Hence
\[
 |\dist(v,Y_n)-\dist(v,SY_0)|
 \leq b^{-1}(2\|v\|+1)\|S_n-S\|\longrightarrow0.
\]
Continuity on $K$ gives equality of the distance functions of $SY_0$
and $f(x^\infty)$ on $(v_i)$, hence everywhere. Both spaces are closed,
so $f(x^\infty)=SY_0\simeq_X f(x^0)$. This contradicts reflection of
$E_1$. The reduction $E_1\leq_B\ek$ gives the other assertion.
\end{proof}

\section{The lower bound}

\begin{proof}[Proof of the $E_0$ assertion in Theorem~\ref{main}]
We give the category argument for the lower bound, following the method
of \cite[Theorem~6, preprint numbering]{CC} and \cite[Section~2]{N}. Choose a normalized basic sequence
$(e_j)_{j\geq1}$ in $X$ by the basic sequence theorem \cite{AK}.
Write $M=\sup_j\|e_j^*\|<\infty$ for the bound on its coordinate
functionals on the closed span. For $a\in C$ put
\[
 V_a=\overline{\operatorname{span}}\{e_{2n-a(n)}:n\geq1\}.
\]
This assignment is Borel by testing finite rational combinations.
Eventual agreement gives a common tail with complementary heads of
equal finite dimension, hence isomorphism. If $a\ne b$, a selected
unit vector in $V_a$ omitted by $V_b$ has distance at least $1/M$
from $V_b$, by its coordinate functional. Thus $V_a$ and $V_b$
cannot be $R_{1/(2M)}$-related. Lemma~\ref{cover} shows that the
analytic relation $a\,E\,b\iff V_a\simeq_X V_b$ has countable classes.

By the Kuratowski--Ulam theorem $E$ is meagre in $C^2$. Choose decreasing
dense open sets $D_n\subset C^2$ whose intersection misses $E$. We
construct a continuous map $h$ by concatenating words. At step $n$ choose
two distinct binary words $s_n^0,s_n^1$ of the same positive length.
For every pair of prefixes $p,q$ already constructed and $i\ne j$,
require
\[
 [p^\frown s_n^i]\times[q^\frown s_n^j]\subset D_n ,
\]
where brackets denote cylinders and initially both prefixes are empty.
Each requirement on a pair of infinite continuations is dense open,
since prefixing maps onto an open rectangle and the two coordinates
may be exchanged. Satisfy the finitely many requirements with distinct
continuations and truncate at a common sufficiently long length.
Now $h(a)=s_1^{a(1)}{}^\frown s_2^{a(2)}{}^\frown\cdots$ preserves
eventual equality. Infinitely many disagreements put $(h(a),h(b))$
in every $D_n$. Thus $a\mapsto V_{h(a)}$ is the required reduction.
\end{proof}

\appendix
\section{An alternative using an automorphic space}

Hamad \cite[Theorem~1.1]{H} gives a different construction over either
scalar field. Its subspace extension property yields a shorter argument
for the non-reductions. We give the details since norm separability of
the acting group matters here.

The space $X$ in that theorem is separable and hereditarily
indecomposable, has a shrinking basis and $X^*\simeq\ell_1$, and
satisfies $\ops(X,X)=\F I+\comp(X,X)$. Thus it is non-Hilbertian and
$\ops(X,X)$ is norm separable by the finite-rank approximation argument
of Corollary~\ref{wz}. Its group $GL(X)$ of invertible operators is
open in this separable Banach algebra and hence Polish. The action
$(T,Y)\mapsto T(Y)$ is Borel. Indeed, for open $U\subset X$,
$\{(T,v):Tv\in U\}$ is a countable union of open rectangles, and
testing whether some $v\in Y$ lies in a rectangle's second factor
is an Effros test.

The theorem gives extension of \emph{every} isomorphism between
closed subspaces to an automorphism of $X$. Thus $\iso$ is precisely
the orbit relation of this action. By the Kechris--Louveau theorem
\cite{KL}, $E_1$ cannot reduce to it. Here one may use the Polish
realization of a Borel Polish group action \cite{BK}. Again
$\ek$ is excluded as well. Hamad's hereditary scalar-plus-compact
formula also gives \eqref{sep}, since $Y^*$ is a quotient of $X^*$,
so Theorem~\ref{main} supplies the lower bound.

\medskip
\noindent\textbf{AI disclosure.} OpenAI's ChatGPT (Codex) was used to
develop the arguments, search the literature and draft the manuscript.

\end{document}